\documentclass[11pt,letterpaper]{article}
\usepackage[left=51bp,right=51bp,top=54bp,bottom=57bp]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{charter,helvet}
\usepackage{amsmath,amssymb,bm}
\usepackage{graphicx,xcolor,tikz}
\usepackage[expansion=false,protrusion=false]{microtype}
\usepackage[unicode,pdfencoding=auto]{hyperref}
\definecolor{Ink}{HTML}{24231D}
\definecolor{Rust}{HTML}{9E3218}
\definecolor{Dim}{HTML}{59564D}
\definecolor{Rule}{HTML}{A7A293}
\definecolor{Faint}{HTML}{D0C9B9}
\input glyphtounicode
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\IfFileExists{newsreader.tfm}{%
  \pdfglyphtounicode{index1}{0020}
\pdfglyphtounicode{index204}{0021}
\pdfglyphtounicode{index215}{0022}
\pdfglyphtounicode{index244}{0023}
\pdfglyphtounicode{index246}{0024}
\pdfglyphtounicode{index284}{0025}
\pdfglyphtounicode{index306}{0026}
\pdfglyphtounicode{index214}{0027}
\pdfglyphtounicode{index229}{0028}
\pdfglyphtounicode{index230}{0029}
\pdfglyphtounicode{index235}{002A}
\pdfglyphtounicode{index285}{002B}
\pdfglyphtounicode{index197}{002C}
\pdfglyphtounicode{index202}{002D}
\pdfglyphtounicode{index201}{002E}
\pdfglyphtounicode{index220}{002F}
\pdfglyphtounicode{index250}{0030}
\pdfglyphtounicode{index251}{0031}
\pdfglyphtounicode{index252}{0032}
\pdfglyphtounicode{index253}{0033}
\pdfglyphtounicode{index254}{0034}
\pdfglyphtounicode{index255}{0035}
\pdfglyphtounicode{index256}{0036}
\pdfglyphtounicode{index257}{0037}
\pdfglyphtounicode{index258}{0038}
\pdfglyphtounicode{index259}{0039}
\pdfglyphtounicode{index199}{003A}
\pdfglyphtounicode{index198}{003B}
\pdfglyphtounicode{index293}{003C}
\pdfglyphtounicode{index290}{003D}
\pdfglyphtounicode{index294}{003E}
\pdfglyphtounicode{index206}{003F}
\pdfglyphtounicode{index238}{0040}
\pdfglyphtounicode{index3}{0041}
\pdfglyphtounicode{index4}{0042}
\pdfglyphtounicode{index5}{0043}
\pdfglyphtounicode{index6}{0044}
\pdfglyphtounicode{index7}{0045}
\pdfglyphtounicode{index8}{0046}
\pdfglyphtounicode{index9}{0047}
\pdfglyphtounicode{index10}{0048}
\pdfglyphtounicode{index11}{0049}
\pdfglyphtounicode{index12}{004A}
\pdfglyphtounicode{index13}{004B}
\pdfglyphtounicode{index14}{004C}
\pdfglyphtounicode{index15}{004D}
\pdfglyphtounicode{index16}{004E}
\pdfglyphtounicode{index17}{004F}
\pdfglyphtounicode{index18}{0050}
\pdfglyphtounicode{index19}{0051}
\pdfglyphtounicode{index20}{0052}
\pdfglyphtounicode{index21}{0053}
\pdfglyphtounicode{index22}{0054}
\pdfglyphtounicode{index23}{0055}
\pdfglyphtounicode{index24}{0056}
\pdfglyphtounicode{index25}{0057}
\pdfglyphtounicode{index26}{0058}
\pdfglyphtounicode{index27}{0059}
\pdfglyphtounicode{index28}{005A}
\pdfglyphtounicode{index231}{005B}
\pdfglyphtounicode{index221}{005C}
\pdfglyphtounicode{index232}{005D}
\pdfglyphtounicode{index292}{005E}
\pdfglyphtounicode{index225}{005F}
\pdfglyphtounicode{index163}{0060}
\pdfglyphtounicode{index82}{0061}
\pdfglyphtounicode{index83}{0062}
\pdfglyphtounicode{index84}{0063}
\pdfglyphtounicode{index85}{0064}
\pdfglyphtounicode{index86}{0065}
\pdfglyphtounicode{index87}{0066}
\pdfglyphtounicode{index88}{0067}
\pdfglyphtounicode{index89}{0068}
\pdfglyphtounicode{index90}{0069}
\pdfglyphtounicode{index91}{006A}
\pdfglyphtounicode{index92}{006B}
\pdfglyphtounicode{index93}{006C}
\pdfglyphtounicode{index94}{006D}
\pdfglyphtounicode{index95}{006E}
\pdfglyphtounicode{index96}{006F}
\pdfglyphtounicode{index97}{0070}
\pdfglyphtounicode{index98}{0071}
\pdfglyphtounicode{index99}{0072}
\pdfglyphtounicode{index100}{0073}
\pdfglyphtounicode{index101}{0074}
\pdfglyphtounicode{index102}{0075}
\pdfglyphtounicode{index103}{0076}
\pdfglyphtounicode{index104}{0077}
\pdfglyphtounicode{index105}{0078}
\pdfglyphtounicode{index106}{0079}
\pdfglyphtounicode{index107}{007A}
\pdfglyphtounicode{index233}{007B}
\pdfglyphtounicode{index222}{007C}
\pdfglyphtounicode{index234}{007D}
\pdfglyphtounicode{index291}{007E}

  \pdfmapline{+newsreader Newsreader16pt-Regular <newsreader.enc <newsreader.ttf}
  \font\titleface=newsreader at 32bp
  \font\chapterface=newsreader at 28bp
  \font\subface=newsreader at 18.5bp
}{%
  \newcommand{\titleface}{\rmfamily\fontsize{28bp}{32bp}\selectfont}
  \newcommand{\chapterface}{\rmfamily\fontsize{25bp}{28bp}\selectfont}
  \newcommand{\subface}{\rmfamily\fontsize{17bp}{20bp}\selectfont}
}
\newcommand{\labsize}[1]{\sffamily\fontsize{#1bp}{\dimexpr#1bp+3bp\relax}\selectfont}
\newcommand{\plain}[2]{\rmfamily\fontsize{#1bp}{#2bp}\selectfont}
\newcommand{\bodytype}{\plain{11.65}{16.05}}

\newcommand{\LTS}{https://lefttosolve.com/physics/p/shastry-sutherland-dimer-phase-boundary}
\newcommand{\GH}{https://github.com/ajghergich/math-is-hard}
\newcommand{\ReleaseTag}{shastry-sutherland-2026-12-29}
\newcommand{\Code}{\GH/tree/\ReleaseTag/results/shastry-sutherland}
\newcommand{\Files}{\GH/blob/\ReleaseTag/results/shastry-sutherland}
\newcommand{\Release}{\GH/releases/tag/\ReleaseTag}
\newcommand{\Lower}{\Files/lower}
\newcommand{\Upper}{\Files/upper/calculation}
\newcommand{\Orcid}{https://orcid.org/0009-0001-7891-1897}
\newcommand{\PR}[2]{\href{https://github.com/lefttosolve2/open-math-agents/pull/#1}{#2}}
\newcommand{\linked}[2]{\href{#1}{\underline{#2}}}
\newcommand{\code}[1]{{\ttfamily\fontsize{10bp}{12bp}\selectfont #1}}
\newcommand{\gd}{g_{\mathrm d}}
\newcommand{\Sd}{\mathbf S}
\newcommand{\KK}{\mathcal K}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\opnorm}[1]{\lVert #1\rVert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\running}{29 DECEMBER 2026}
\newcommand{\PageTotal}{9}
\AddToHook{shipout/foreground}{%
  \put(51,-34){\makebox[510bp][l]{\labsize{8.25}\bfseries\color{Rust}MATHEMATICAL PHYSICS\quad /\quad PREPRINT\hfill\color{Dim}\running}}
  \put(51,-44){\color{Ink}\rule{510bp}{.72bp}}
  \put(51,-746){\color{Rule}\rule{510bp}{.6bp}}
  \put(51,-764){\makebox[510bp][l]{\labsize{8.6}\href{\Orcid}{\color{Ink}\bfseries AJ Ghergich}\hspace{15bp}\color{Dim}Shastry--Sutherland model\hfill\color{Ink}\bfseries\thepage\quad /\quad\PageTotal}}
  \put(51,-764){\makebox[510bp][c]{\labsize{8.6}\bfseries\href{\Release}{Code and certificates}}}%
}
\newbox\pagebody
\newenvironment{paperpage}[2]{%
  \clearpage\gdef\running{#1}%
  \pdfbookmark[0]{#2}{section\thepage}%
  \setbox\pagebody=\vbox\bgroup
  \hsize=\textwidth\linewidth=\hsize\columnwidth=\hsize
  \bodytype\color{Ink}
  \rightskip=0pt plus 1.55em\parfillskip=0pt plus 1fil
  \abovedisplayskip=6bp \belowdisplayskip=6bp
  \abovedisplayshortskip=3bp \belowdisplayshortskip=4bp
  \jot=2.5bp
}{%
  \par\egroup
  \typeout{BODY \thepage: \the\dimexpr\ht\pagebody+\dp\pagebody\relax; LIMIT \the\textheight}
  \nointerlineskip\vbox to \textheight{\unvbox\pagebody\vfil}%
  \clearpage
}
\newcommand{\chaptertitle}[1]{\nointerlineskip\vbox to 31bp{\vfil\hbox{\chapterface #1}}\par\vskip 6bp}
\newcommand{\subhead}[1]{\par\vskip 8.5bp\nointerlineskip\hbox{\subface #1}\par}
\newcommand{\thinrule}{\par\vskip 6bp{\color{Rule}\hrule height .6bp}\par}
\newcommand{\diagram}[1]{\par\nointerlineskip\hbox to \linewidth{\hss #1\hss}\par}
\newcommand{\figuretext}[2]{\par\begingroup\labsize{9.35}\color{Dim}\textbf{Figure #1.}\enspace #2\par\endgroup}
\newcommand{\detail}[1]{\par\begingroup\plain{10.6}{14.25}\color{Dim}#1\par\endgroup}
\newcommand{\centre}[1]{\par\nointerlineskip\hbox to \linewidth{\hfil #1\hfil}\par}
\newcommand{\pagenote}[1]{\vfil\thinrule\detail{#1}}
\newcommand{\citationline}[2]{\par\noindent\begingroup\hangindent=23bp\hangafter=1
  \makebox[23bp][l]{\labsize{9.7}\bfseries [#1]}#2\par\endgroup}
\renewenvironment{abstract}{\par}{\par}
\renewcommand{\maketitle}{%
  \nointerlineskip\vbox to 32bp{\vfil\hbox{\titleface Bounding the end of the dimer phase}}
  \vskip 7bp
  \hbox{\color{Dim}\plain{17.8}{21}The spin-\(\frac12\) Shastry--Sutherland model}
  \vskip 15bp
  \hbox to \linewidth{\labsize{10.5}\href{\Orcid}{\color{Ink}\bfseries AJ Ghergich}\hspace{18bp}{\labsize{10}\color{Dim}Independent researcher}\hfill{\labsize{9.3}\href{\Orcid}{ORCID\quad 0009-0001-7891-1897}}}
  \vskip 7bp\thinrule
}

\newcommand{\IntervalFigure}{%
\begin{tikzpicture}[x=1bp,y=-1bp,inner sep=0pt,outer sep=0pt]
\path[use as bounding box] (0,0) rectangle (510,166);
\node[anchor=base west,text=Ink] at (0,12) {\labsize{10.6}\bfseries LTS starting thresholds};
\node[anchor=base east,text=Ink] at (510,12) {\labsize{10.3}\bfseries Starting width 0.075};
\draw[Rule,line width=0.7bp] (43,28) -- (467,28);
\draw[Rule,line width=0.5bp] (43,25.6) -- (43,30.4);
\draw[Rule,line width=0.5bp] (71.26667,25.6) -- (71.26667,30.4);
\draw[Rule,line width=0.5bp] (99.53333,25.6) -- (99.53333,30.4);
\draw[Rule,line width=0.5bp] (127.8,25.6) -- (127.8,30.4);
\draw[Rule,line width=0.5bp] (156.06667,25.6) -- (156.06667,30.4);
\draw[Rule,line width=0.5bp] (184.33333,25.6) -- (184.33333,30.4);
\draw[Rule,line width=0.5bp] (212.6,25.6) -- (212.6,30.4);
\draw[Rule,line width=0.5bp] (240.86667,25.6) -- (240.86667,30.4);
\draw[Rule,line width=0.5bp] (269.13333,25.6) -- (269.13333,30.4);
\draw[Rule,line width=0.5bp] (297.4,25.6) -- (297.4,30.4);
\draw[Rule,line width=0.5bp] (325.66667,25.6) -- (325.66667,30.4);
\draw[Rule,line width=0.5bp] (353.93333,25.6) -- (353.93333,30.4);
\draw[Rule,line width=0.5bp] (382.2,25.6) -- (382.2,30.4);
\draw[Rule,line width=0.5bp] (410.46667,25.6) -- (410.46667,30.4);
\draw[Rule,line width=0.5bp] (438.73333,25.6) -- (438.73333,30.4);
\draw[Rule,line width=0.5bp] (467,25.6) -- (467,30.4);
\draw[Ink,line width=1.7bp] (43,28) -- (467,28);
\draw[draw=Ink,fill=Ink,line width=1.3bp] (43,28) circle[radius=2.6bp];
\node[anchor=base,text=Ink] at (43,44) {\labsize{10.3}0.63};
\draw[draw=Ink,fill=Ink,line width=1.3bp] (467,28) circle[radius=2.6bp];
\node[anchor=base,text=Ink] at (467,44) {\labsize{10.3}0.7050};
\node[anchor=base west,text=Ink] at (0,69) {\labsize{10.6}\bfseries Other authors' proposals};
\node[anchor=base east,text=Ink] at (510,69) {\labsize{10.3}\bfseries 64.1\% narrower};
\draw[Rule,line width=0.7bp] (43,85) -- (467,85);
\draw[Rule,line width=0.5bp] (43,82.6) -- (43,87.4);
\draw[Rule,line width=0.5bp] (71.26667,82.6) -- (71.26667,87.4);
\draw[Rule,line width=0.5bp] (99.53333,82.6) -- (99.53333,87.4);
\draw[Rule,line width=0.5bp] (127.8,82.6) -- (127.8,87.4);
\draw[Rule,line width=0.5bp] (156.06667,82.6) -- (156.06667,87.4);
\draw[Rule,line width=0.5bp] (184.33333,82.6) -- (184.33333,87.4);
\draw[Rule,line width=0.5bp] (212.6,82.6) -- (212.6,87.4);
\draw[Rule,line width=0.5bp] (240.86667,82.6) -- (240.86667,87.4);
\draw[Rule,line width=0.5bp] (269.13333,82.6) -- (269.13333,87.4);
\draw[Rule,line width=0.5bp] (297.4,82.6) -- (297.4,87.4);
\draw[Rule,line width=0.5bp] (325.66667,82.6) -- (325.66667,87.4);
\draw[Rule,line width=0.5bp] (353.93333,82.6) -- (353.93333,87.4);
\draw[Rule,line width=0.5bp] (382.2,82.6) -- (382.2,87.4);
\draw[Rule,line width=0.5bp] (410.46667,82.6) -- (410.46667,87.4);
\draw[Rule,line width=0.5bp] (438.73333,82.6) -- (438.73333,87.4);
\draw[Rule,line width=0.5bp] (467,82.6) -- (467,87.4);
\draw[Ink,line width=1.7bp] (168.95259,85) -- (321.03093,85);
\draw[draw=Ink,fill=Ink,line width=1.3bp] (168.95259,85) circle[radius=2.6bp];
\node[anchor=base,text=Ink] at (168.95259,101) {\labsize{10.3}0.65227935};
\draw[draw=Ink,fill=Ink,line width=1.3bp] (321.03093,85) circle[radius=2.6bp];
\node[anchor=base,text=Ink] at (321.03093,101) {\labsize{10.3}0.67918};
\node[anchor=base west,text=Rust] at (0,126) {\labsize{10.6}\bfseries This work};
\node[anchor=base east,text=Rust] at (510,126) {\labsize{10.3}\bfseries 72.6\% narrower};
\draw[Rule,line width=0.7bp] (43,142) -- (467,142);
\draw[Rule,line width=0.5bp] (43,139.6) -- (43,144.4);
\draw[Rule,line width=0.5bp] (71.26667,139.6) -- (71.26667,144.4);
\draw[Rule,line width=0.5bp] (99.53333,139.6) -- (99.53333,144.4);
\draw[Rule,line width=0.5bp] (127.8,139.6) -- (127.8,144.4);
\draw[Rule,line width=0.5bp] (156.06667,139.6) -- (156.06667,144.4);
\draw[Rule,line width=0.5bp] (184.33333,139.6) -- (184.33333,144.4);
\draw[Rule,line width=0.5bp] (212.6,139.6) -- (212.6,144.4);
\draw[Rule,line width=0.5bp] (240.86667,139.6) -- (240.86667,144.4);
\draw[Rule,line width=0.5bp] (269.13333,139.6) -- (269.13333,144.4);
\draw[Rule,line width=0.5bp] (297.4,139.6) -- (297.4,144.4);
\draw[Rule,line width=0.5bp] (325.66667,139.6) -- (325.66667,144.4);
\draw[Rule,line width=0.5bp] (353.93333,139.6) -- (353.93333,144.4);
\draw[Rule,line width=0.5bp] (382.2,139.6) -- (382.2,144.4);
\draw[Rule,line width=0.5bp] (410.46667,139.6) -- (410.46667,144.4);
\draw[Rule,line width=0.5bp] (438.73333,139.6) -- (438.73333,144.4);
\draw[Rule,line width=0.5bp] (467,139.6) -- (467,144.4);
\draw[Rust,line width=4.3bp] (196.04967,142) -- (312.26827,142);
\draw[draw=Rust,fill=Rust,line width=1.3bp] (196.04967,142) circle[radius=4.1bp];
\node[anchor=base,text=Rust] at (196.04967,158) {\labsize{10.3}\bfseries 0.657072465};
\draw[draw=Rust,fill=Rust,line width=1.3bp] (312.26827,142) circle[radius=4.1bp];
\node[anchor=base,text=Rust] at (312.26827,158) {\labsize{10.3}\bfseries 0.677630};
\end{tikzpicture}}

\newcommand{\PatchFigure}{%
\begin{tikzpicture}[x=1bp,y=-1bp,inner sep=0pt,outer sep=0pt]
\path[use as bounding box] (0,0) rectangle (510,166);
\node[anchor=base,text=Ink] at (85,12) {\labsize{10.3}\bfseries Patch A};
\draw[Faint,line width=0.45bp] (34.3,132.7) -- (135.7,132.7);
\draw[Faint,line width=0.45bp] (34.3,115.8) -- (135.7,115.8);
\draw[Faint,line width=0.45bp] (34.3,98.9) -- (135.7,98.9);
\draw[Faint,line width=0.45bp] (34.3,82) -- (135.7,82);
\draw[Faint,line width=0.45bp] (34.3,65.1) -- (135.7,65.1);
\draw[Faint,line width=0.45bp] (34.3,48.2) -- (135.7,48.2);
\draw[Faint,line width=0.45bp] (34.3,31.3) -- (135.7,31.3);
\draw[Faint,line width=0.45bp] (34.3,132.7) -- (34.3,31.3);
\draw[Faint,line width=0.45bp] (51.2,132.7) -- (51.2,31.3);
\draw[Faint,line width=0.45bp] (68.1,132.7) -- (68.1,31.3);
\draw[Faint,line width=0.45bp] (85,132.7) -- (85,31.3);
\draw[Faint,line width=0.45bp] (101.9,132.7) -- (101.9,31.3);
\draw[Faint,line width=0.45bp] (118.8,132.7) -- (118.8,31.3);
\draw[Faint,line width=0.45bp] (135.7,132.7) -- (135.7,31.3);
\draw[Rust,line width=2.65bp] (51.2,82) -- (68.1,65.1);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (51.2,82) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (68.1,65.1) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (68.1,82) -- (85,98.9);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (68.1,82) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (85,98.9) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (68.1,48.2) -- (85,65.1);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (68.1,48.2) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (85,65.1) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (85,115.8) -- (101.9,98.9);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (85,115.8) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (101.9,98.9) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (85,82) -- (101.9,65.1);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (85,82) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (101.9,65.1) circle[radius=2.46bp];
\draw[Ink,line width=1.25bp] (85,48.2) -- (101.9,31.3);
\draw[draw=Ink,fill=white,line width=0.87bp] (85,48.2) circle[radius=2.46bp];
\draw[draw=Ink,fill=white,line width=0.87bp] (101.9,31.3) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (101.9,82) -- (118.8,98.9);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (101.9,82) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (118.8,98.9) circle[radius=2.46bp];
\draw[Ink,line width=1.25bp] (101.9,48.2) -- (118.8,65.1);
\draw[draw=Ink,fill=white,line width=0.87bp] (101.9,48.2) circle[radius=2.46bp];
\draw[draw=Ink,fill=white,line width=0.87bp] (118.8,65.1) circle[radius=2.46bp];
\draw[Ink,line width=1.25bp] (118.8,82) -- (135.7,65.1);
\draw[draw=Ink,fill=white,line width=0.87bp] (118.8,82) circle[radius=2.46bp];
\draw[draw=Ink,fill=white,line width=0.87bp] (135.7,65.1) circle[radius=2.46bp];
\node[anchor=base,text=Dim] at (85,156) {\labsize{9.6}9 dimers};
\node[anchor=base,text=Ink] at (255,12) {\labsize{10.3}\bfseries Patch B};
\draw[Faint,line width=0.45bp] (204.3,132.7) -- (305.7,132.7);
\draw[Faint,line width=0.45bp] (204.3,115.8) -- (305.7,115.8);
\draw[Faint,line width=0.45bp] (204.3,98.9) -- (305.7,98.9);
\draw[Faint,line width=0.45bp] (204.3,82) -- (305.7,82);
\draw[Faint,line width=0.45bp] (204.3,65.1) -- (305.7,65.1);
\draw[Faint,line width=0.45bp] (204.3,48.2) -- (305.7,48.2);
\draw[Faint,line width=0.45bp] (204.3,31.3) -- (305.7,31.3);
\draw[Faint,line width=0.45bp] (204.3,132.7) -- (204.3,31.3);
\draw[Faint,line width=0.45bp] (221.2,132.7) -- (221.2,31.3);
\draw[Faint,line width=0.45bp] (238.1,132.7) -- (238.1,31.3);
\draw[Faint,line width=0.45bp] (255,132.7) -- (255,31.3);
\draw[Faint,line width=0.45bp] (271.9,132.7) -- (271.9,31.3);
\draw[Faint,line width=0.45bp] (288.8,132.7) -- (288.8,31.3);
\draw[Faint,line width=0.45bp] (305.7,132.7) -- (305.7,31.3);
\draw[Ink,line width=1.25bp] (204.3,82) -- (221.2,98.9);
\draw[draw=Ink,fill=white,line width=0.87bp] (204.3,82) circle[radius=2.46bp];
\draw[draw=Ink,fill=white,line width=0.87bp] (221.2,98.9) circle[radius=2.46bp];
\draw[Ink,line width=1.25bp] (221.2,115.8) -- (238.1,98.9);
\draw[draw=Ink,fill=white,line width=0.87bp] (221.2,115.8) circle[radius=2.46bp];
\draw[draw=Ink,fill=white,line width=0.87bp] (238.1,98.9) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (221.2,82) -- (238.1,65.1);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (221.2,82) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (238.1,65.1) circle[radius=2.46bp];
\draw[Ink,line width=1.25bp] (238.1,115.8) -- (255,132.7);
\draw[draw=Ink,fill=white,line width=0.87bp] (238.1,115.8) circle[radius=2.46bp];
\draw[draw=Ink,fill=white,line width=0.87bp] (255,132.7) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (238.1,82) -- (255,98.9);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (238.1,82) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (255,98.9) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (238.1,48.2) -- (255,65.1);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (238.1,48.2) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (255,65.1) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (255,115.8) -- (271.9,98.9);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (255,115.8) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (271.9,98.9) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (255,82) -- (271.9,65.1);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (255,82) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (271.9,65.1) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (271.9,82) -- (288.8,98.9);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (271.9,82) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (288.8,98.9) circle[radius=2.46bp];
\node[anchor=base,text=Dim] at (255,156) {\labsize{9.6}9 dimers};
\node[anchor=base,text=Ink] at (425,12) {\labsize{10.3}\bfseries Both patches};
\draw[Faint,line width=0.45bp] (374.3,132.7) -- (475.7,132.7);
\draw[Faint,line width=0.45bp] (374.3,115.8) -- (475.7,115.8);
\draw[Faint,line width=0.45bp] (374.3,98.9) -- (475.7,98.9);
\draw[Faint,line width=0.45bp] (374.3,82) -- (475.7,82);
\draw[Faint,line width=0.45bp] (374.3,65.1) -- (475.7,65.1);
\draw[Faint,line width=0.45bp] (374.3,48.2) -- (475.7,48.2);
\draw[Faint,line width=0.45bp] (374.3,31.3) -- (475.7,31.3);
\draw[Faint,line width=0.45bp] (374.3,132.7) -- (374.3,31.3);
\draw[Faint,line width=0.45bp] (391.2,132.7) -- (391.2,31.3);
\draw[Faint,line width=0.45bp] (408.1,132.7) -- (408.1,31.3);
\draw[Faint,line width=0.45bp] (425,132.7) -- (425,31.3);
\draw[Faint,line width=0.45bp] (441.9,132.7) -- (441.9,31.3);
\draw[Faint,line width=0.45bp] (458.8,132.7) -- (458.8,31.3);
\draw[Faint,line width=0.45bp] (475.7,132.7) -- (475.7,31.3);
\draw[Ink,line width=1.25bp] (374.3,82) -- (391.2,98.9);
\draw[draw=Ink,fill=white,line width=0.87bp] (374.3,82) circle[radius=2.46bp];
\draw[draw=Ink,fill=white,line width=0.87bp] (391.2,98.9) circle[radius=2.46bp];
\draw[Ink,line width=1.25bp] (391.2,115.8) -- (408.1,98.9);
\draw[draw=Ink,fill=white,line width=0.87bp] (391.2,115.8) circle[radius=2.46bp];
\draw[draw=Ink,fill=white,line width=0.87bp] (408.1,98.9) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (391.2,82) -- (408.1,65.1);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (391.2,82) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (408.1,65.1) circle[radius=2.46bp];
\draw[Ink,line width=1.25bp] (408.1,115.8) -- (425,132.7);
\draw[draw=Ink,fill=white,line width=0.87bp] (408.1,115.8) circle[radius=2.46bp];
\draw[draw=Ink,fill=white,line width=0.87bp] (425,132.7) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (408.1,82) -- (425,98.9);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (408.1,82) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (425,98.9) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (408.1,48.2) -- (425,65.1);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (408.1,48.2) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (425,65.1) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (425,115.8) -- (441.9,98.9);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (425,115.8) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (441.9,98.9) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (425,82) -- (441.9,65.1);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (425,82) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (441.9,65.1) circle[radius=2.46bp];
\draw[Ink,line width=1.25bp] (425,48.2) -- (441.9,31.3);
\draw[draw=Ink,fill=white,line width=0.87bp] (425,48.2) circle[radius=2.46bp];
\draw[draw=Ink,fill=white,line width=0.87bp] (441.9,31.3) circle[radius=2.46bp];
\draw[Rust,line width=2.65bp] (441.9,82) -- (458.8,98.9);
\draw[draw=Rust,fill=Rust,line width=0.87bp] (441.9,82) circle[radius=2.46bp];
\draw[draw=Rust,fill=Rust,line width=0.87bp] (458.8,98.9) circle[radius=2.46bp];
\draw[Ink,line width=1.25bp] (441.9,48.2) -- (458.8,65.1);
\draw[draw=Ink,fill=white,line width=0.87bp] (441.9,48.2) circle[radius=2.46bp];
\draw[draw=Ink,fill=white,line width=0.87bp] (458.8,65.1) circle[radius=2.46bp];
\draw[Ink,line width=1.25bp] (458.8,82) -- (475.7,65.1);
\draw[draw=Ink,fill=white,line width=0.87bp] (458.8,82) circle[radius=2.46bp];
\draw[draw=Ink,fill=white,line width=0.87bp] (475.7,65.1) circle[radius=2.46bp];
\node[anchor=base,text=Dim] at (425,156) {\labsize{9.6}12 distinct dimers};
\end{tikzpicture}}

\newcommand{\EnergyFigure}{%
\begin{tikzpicture}[x=1bp,y=-1bp,inner sep=0pt,outer sep=0pt]
\path[use as bounding box] (0,0) rectangle (510,168);
\node[anchor=base west,text=Dim] at (0,12) {\labsize{8.5}\bfseries ENERGY UPPER ESTIMATE RELATIVE TO DIMERS};
\node[anchor=base east,text=Dim] at (510,12) {\labsize{9.4}Millionths per spin};
\draw[Rule,line width=0.48bp,dash pattern=on 2bp off 2.6bp] (58,122) -- (494,122);
\node[anchor=base east,text=Dim] at (48,125) {\labsize{9.5}\(\mathord{-}\)0.5};
\draw[Ink,line width=0.92bp] (58,81) -- (494,81);
\node[anchor=base east,text=Dim] at (48,84) {\labsize{9.5}0};
\draw[Rule,line width=0.48bp,dash pattern=on 2bp off 2.6bp] (58,40) -- (494,40);
\node[anchor=base east,text=Dim] at (48,43) {\labsize{9.5}+0.5};
\draw[Rust,line width=1.8bp] (58,55.92151) -- (494,140.04292);
\draw[Dim,line width=0.68bp,dash pattern=on 2bp off 2.6bp] (154.88889,74.61515) -- (154.88889,149);
\draw[draw=Rust,fill=white,line width=1.15bp] (154.88889,74.61515) circle[radius=3.6bp];
\node[anchor=base,text=Ink] at (154.88889,163) {\labsize{10.3}\bfseries 0.677629};
\node[anchor=base,text=Ink] at (150.88889,55) {\labsize{9.5}+0.07786};
\draw[Dim,line width=0.68bp,dash pattern=on 2bp off 2.6bp] (397.11111,121.34927) -- (397.11111,149);
\draw[draw=Rust,fill=Rust,line width=1.15bp] (397.11111,121.34927) circle[radius=3.6bp];
\node[anchor=base,text=Rust] at (397.11111,163) {\labsize{10.3}\bfseries 0.677630};
\node[anchor=base east,text=Rust] at (388.11111,138) {\labsize{9.7}\bfseries \(\boldsymbol{-}\)0.49206};
\node[anchor=base east,text=Dim] at (494,75) {\labsize{9.6}Dimer energy};
\node[anchor=base east,text=Dim] at (510,163) {\labsize{9.4}Coupling \(g\)};
\end{tikzpicture}}

\hypersetup{colorlinks=true,urlcolor=Rust,linkcolor=Rust,citecolor=Rust,
 pdftitle={Revision 2 | Bounding the end of the dimer phase in the spin-1/2 Shastry-Sutherland model},
 pdfauthor={AJ Ghergich},pdfsubject={Manuscript revision 2. Conditional computer-assisted bounds for the thermodynamic dimer transition},
 pdfkeywords={quantum magnet, Shastry-Sutherland model, dimer, tensor network, computer-assisted bounds}}
\title{Bounding the end of the dimer phase in the spin-\(\tfrac12\) Shastry--Sutherland model}
\author{AJ Ghergich}
\date{29 December 2026}
\begin{document}
\begin{paperpage}{REVISION 2\quad / \quad 29 DECEMBER 2026}{The interval}
\maketitle
\vskip 2bp
\begin{abstract}
Let \(g\) be the ratio of edge to diagonal coupling. On the infinite square lattice the dimer state minimizes energy per spin up to a critical value \(\gd\). Under the numerical assumptions on page~8,
\vskip 11bp
\centre{\color{Rust}\fontsize{19.5bp}{22bp}\selectfont 0.657072465\enspace\(\leq\,\gd\,\leq\)\enspace 0.677630}
\vskip 7bp
In Shastry and Sutherland's 1981 model~[1], selected diagonals pair the spins into dimers. A dimer and two edges form a \emph{frustrated} triangle. All three bonds favor opposite spins, yet even classical spins cannot be antiparallel on all three. In the dimer state each pair forms a singlet of total spin zero. The two edges couple a third spin to this sum and cancel~[3]. As \(g\) rises, the dimer energy stays fixed while a rival state's energy can fall.

In 1999, experiments and theory identified this lattice in \(\mathrm{SrCu_2(BO_3)_2}\)~[2,3]. Pressure alters the couplings. Neutron scattering under pressure found evidence for four-spin singlets~[4]. The bounds constrain the dimer phase in the ideal model. They do not predict a transition pressure.
\end{abstract}
\subhead{What the bounds add}
Corboz and Mila estimated \(\gd\) at \(0.675(2)\) in 2013~[5]. Readers can \linked{\Release}{replay both calculations} behind our wider interval. Two overlapping patches rule out \emph{every} lower-energy state through the left endpoint. At the right endpoint we construct \emph{one}. The exact transition remains open.
\vskip 3bp\thinrule
\vskip 9bp
\diagram{\IntervalFigure}
\figuretext{1}{All three intervals share one scale. The middle row combines the strongest open proposals by other authors on \linked{\LTS}{Left to Solve (LTS)} on December 29, 2026. Page~9 gives the sources and the two smaller submissions.}
Both \(0.655\) and \(0.678\) lay inside the middle interval. Our bounds put them on opposite sides of the transition. We close \textbf{23.6\% of the remaining gap}. Counting everyone's work, the width has fallen by \textbf{72.6\%} from the original LTS range of \(0.63\) to \(0.7050\).
\end{paperpage}

\begin{paperpage}{THE MODEL AND THE LOWER BOUND}{The lattice and two patches}
\chaptertitle{Why the pairs hold}
Place a spin \(\tfrac12\) at each vertex of the square lattice. Use the plaquettes whose lower left corner \((x,y)\) has \(x+y\) odd. Draw the rising diagonal when \(x\) is even and the falling diagonal when \(x\) is odd. Each spin belongs to one diagonal, called a dimer.

Take the dimer coupling as the energy unit. On a periodic square of even side at least eight, with \(n\) spins, let \(S\) sum \(\Sd_i\cdot\Sd_j\) over square edges. On a dimer \(j\), the operator \(P_j=\tfrac34 I+\Sd_{j,1}\cdot\Sd_{j,2}\) projects onto the three triplet states. Thus
\[
  D=\sum_j P_j,\qquad H(g)+\tfrac{3n}{8}I=D+gS.
\]
The product of dimer singlets has zero expectation on the right. If \(e_0(g)\) denotes the limiting ground energy per spin, the question is where \(\gd=\sup\{g\ge 0:e_0(g)=-3/8\}\) lies.
\vskip 11bp
\diagram{\PatchFigure}
\figuretext{2}{Rotate A by \(R(x,y)=(1-y,x)\) about \((1/2,1/2)\) to get B. Each grid has \((0,1)\) at its center, with \(y\) increasing upward. Count the six shared dimers with filled ends twice and those with hollow ends once.}
\subhead{What a local bound has to prove}
Let \(N_i=\sum_{j\in i}P_j\) for \(i=A,B\), and \(N=N_A+N_B\). Sum every placement of a local operator under the eight maps \(R^j,R^jG\), \(0\le j<4\), with \(G(x,y)=(y-1,x+1)\), followed by translations by all vectors in \(2\mathbb Z^2\) modulo the period. Call this sum \(\Omega\). Keep repeated placements. Each of the 18 dimer occurrences produces four images of each orientation. Translating these images covers every dimer \(18\cdot4=72\) times, so \(\Omega(N)=72D\).

In the \linked{\Lower/PROOF.md}{lattice calculation}, put \(b=6523/10000\) and \(c=8964/8963\). We seek an operator \(\KK\) on the 12 dimers with
\[
 \Omega(\KK)=8c(D+bS),\qquad \KK\succeq \frac{t'+\alpha}{9}N. \tag{1}
\]
Here \(\succeq\) means that the difference is positive semidefinite. The inequality controls the energy of every state through its triplet count. A local estimate gives \(\alpha\) and the overlap gives \(t'\). Summing multiplies their contribution by \(72/9=8\), the same factor as on the left.
\end{paperpage}

\begin{paperpage}{LOWER BOUND\quad / \quad LOCAL ESTIMATE}{Redistributing the local terms}
\chaptertitle{Changes that cancel on the lattice}
The \linked{\Lower/packet/run.py}{input} gives \(K\) on A and its rotation on B. It adds a Pauli polynomial to a difference of two placements on six dimers, averaged over four patch symmetries. The placements have identical lattice sums. Grouping 11,296 Pauli words by even translation gives a constant 6 per four-spin cell. On each of two dimer bonds the remaining coefficients are \((1,1,-1)\) in the basis \(X\otimes X,Z\otimes Z,XZ\otimes XZ\). The eight square bonds have \(b\) times these coefficients. As \(XZ=-\mathrm iY\), this gives \(\Omega(K_i)=4(D+bS)\) on either placement.

\subhead{A second local comparison}
Let \(R_e\) exchange two disjoint pairs of spins. There are three matchings of the four sites on any two dimers, hence \(3\binom92=108\) terms. With \(d=330301440000\) use the \linked{\Lower/local-args.json}{signed weights} in
\[
 K_1=K-\frac2d\sum_{j=1}^9 u_j P_j-\frac1d\sum_e w_eR_e .
\]
Both weight lists sum to zero. Since \(2P_j\) is the identity plus a swap, the constants cancel. The \linked{\Lower/LOCAL.md}{translation check} retains the pairing of the sites and verifies zero total weight in each of 74 classes on each placement. Thus \(K_1\) has the same lattice sum as \(K\).

Let \(v\) be the patch vacuum, the normalized product of singlets. The supplied columns \(Z_c\) are orthogonal to \(v\). Two spatial signs and spin reversal split the \(\binom{18}{9}=48620\) zero-magnetization basis states into eight blocks. In those blocks the residual tests give
\[
 cK_{1,i}+vv^*+Z_cZ_c^*\succeq \tfrac3{20}I+\alpha N_i/9,\qquad
 \alpha=\frac{27302558253}{1433600000000000}.
\]
Here \(^{*}\) denotes the adjoint.

Project each column of \(Z_c\) onto its specified spin. If the projected matrix has norm at most \(u\) and the error has norm at most \(\epsilon\), then \(Z_cZ_c^*\) changes by at most \(\epsilon(2u+\epsilon)\) in norm. Subtract this cost from \(3/20\) to obtain \(h'\). The vacuum decouples exactly. Include \(\sqrt{h'}v\) with the projected columns in \(W_i\). Spin invariance extends the estimate to every magnetic copy because each integer-spin multiplet has a zero-magnetization vector. This yields \(cK_{1,i}\succeq h'I-W_iW_i^*+\alpha N_i/9\).

\subhead{Moving the two deficits}
Rotate B back to A so both \(W_i\) become the same \(W\). Use \(j=0\) for A and \(j=1\) for B. The factors \(C_j\) fix the vacuum column without mixing it with others. Put \(H_j=C_jC_j^*\). Each column of \(W\) carries two reflection signs. Averaging over the four symmetries cancels products of columns with different signs. Let \(\mathcal P\) retain matching blocks. An exact check gives \(E=\mathcal P(H_0+H_1)-2I\succeq0\). Set
\[
 \Delta_0=W(I-H_0+E)W^*,\quad \Delta_1=W(I-H_1)W^*,\quad
 \KK=c(K_{1,A}+K_{1,B})+\Delta_0^A+\Delta_1^B .
\]
The averaged coefficients change by \(2I-\mathcal P(H_0+H_1)+E=0\). This proves the identity in (1). Dropping \(WEW^*\succeq0\) leaves two deficits with factors \(WC_0,WC_1\). The transfers carry no factor of \(c\).
\end{paperpage}

\begin{paperpage}{LOWER BOUND\quad / \quad OVERLAP}{Extracting the gain from the overlap}
\chaptertitle{How the overlap improves the bound}
Extend each factor \(WC_j\) by the identity on the three dimers belonging only to the other patch. The two vacuum columns on the union account for \(2h'\) on the common singlet product. All other columns are orthogonal to it. On this complement concatenate the remaining columns as \(F=[F_0\ F_1]\). Set
\[
 t=\frac{238}{32853},\qquad B_0=2h'I-\frac t9 N,\qquad M=I-F^*B_0^{-1}F.
\]
For instance, a single triplet on a shared dimer contributes two to \(N\), whereas a triplet on an unshared dimer contributes one. Since \(0\preceq N\preceq18I\) and \(h'>t\), the inverse exists. The two local estimates give
\[
 \KK\succeq (t+\alpha)N/9+B_0-FF^* .
\]
The question is how much of \(B_0\) is left after subtracting \(FF^*\). Separate patch estimates miss the restriction on realizing both deficits at once.

\subhead{A strict inequality on the column space}
The \linked{\Lower/PROOF.md}{pair calculation} splits the columns by total spin and reflection. The 20 nonempty sectors have 295,771 columns on each side, counting each spin multiplet once. The test verifies invertible changes of basis \(Q_i\) with
\[
 Q_i^*M_{ii}Q_i\succeq I,\quad \opnorm{Q_i}\le k_i,\quad
 \opnorm{Q_0^*M_{01}Q_1}\le r .
\]
The \linked{\Lower/STRICT.md}{outward bounds} are \(h'\ge L_0\), \(k_0^2+k_1^2\le T\) and \(r<1\), where
\[
 (L_0,T,r)=10^{-12}(149999548358,\ 7078342175255,\ 999985127017).
\]
Put \(\lambda=(1-r^2)/T\). For transformed arguments of lengths \(x,y\), the quadratic form is at least \(x^2+y^2-2rxy\). Subtract \(\lambda(k_0^2x^2+k_1^2y^2)\). The diagonal coefficients are nonnegative and the determinant is nonnegative because
\[
 (1-\lambda k_0^2)(1-\lambda k_1^2)\ \ge\ 1-\lambda T=r^2 .
\]
Undoing the changes of basis gives \(M\succeq\lambda I\). Hence \(\opnorm{B_0^{-1/2}F}^2\le1-\lambda\), so
\(B_0-FF^*\succeq\lambda B_0\succeq\lambda(L_0-t)N/9\). This includes directions outside the transformed column span. Equation~(1) follows with \(t'=t+\lambda(L_0-t)\). Its right side vanishes on the vacuum.

\subhead{Returning to the infinite lattice}
Sum (1) to get \(8c(D+bS)\succeq8(t'+\alpha)D\). The denominator below is positive. Exact arithmetic gives
\[
 g_*=\frac{bc}{c-t'-\alpha}=0.6570724658106\ldots,\qquad
 \color{Rust}\frac{\floor{10^9g_*}}{10^9}=0.657072465 .
\]
We have \(D+g_*S\succeq0\). Interpolating with \(D\succeq0\) covers every \(0\le g\le g_*\), and the singlet product attains equality. Changing the boundary affects only a number of bounded terms proportional to the perimeter. The change per spin vanishes in the thermodynamic limit.
\pagenote{Rounding check. The \linked{\Lower/controls/trace_bounds.py}{sector reader} reconstructs a slightly weaker upper bound \(r=0.999985127018\) from rounded inputs. Substituting it in the same calculation gives the same lower endpoint to nine decimal places.}
\end{paperpage}

\begin{paperpage}{UPPER BOUND\quad / \quad THE STATE}{One competing state}
\chaptertitle{One competing state}
To beat \(-3/8\) per spin, use a product of square tiles with \(10^{12}\) cells on a side. Bonds between tiles then cost little per spin. A direct sum over all configurations is out of reach.

\subhead{Making a positive tile}
Group four spins into an empty square with lower left corner \((2x,2y)\) in the coordinates of page~2. This shifts the \linked{\Files/upper/sprint6785-20261229/candidate/README.md}{cell convention} in the upper calculation down by one site. Count four internal edges and, toward each of the east and north neighbors, two more edges and one dimer. There are eight edge bonds and two dimers per cell. The reference energy is \(-3/2\).

The \linked{\Upper/review/CONSTRUCTION.md}{G20 tensor} \(\lvert A\rangle\) has one physical index of dimension 16 and four auxiliary indices of dimension 20. Each leg carries spins \((0,1,1,1,0,2,1,0)\). Each entry \(j\) contributes \(2j+1\) magnetic states. For the \linked{\Upper/allow/first-g20/state.json}{positive unit vector} \(s\), set \(r=\operatorname{diag}(s_j^2)\), \(a=1-2^{-24}\) and \(\tau=1-a\opnorm{A}^2\). Tracing out all indices except auxiliary index \(i\) gives the residuals below. The \linked{\Upper/allow/first-g20/grams.log}{exact local test} gives
\[
 R_i=r-a\tr_{\ne i}\lvert A\rangle\langle A\rvert\succ0,\qquad \tr R_i=\tau>0.
\]
The correction below makes all four one-leg marginals equal to \(r\). Indeed, each \(R_i/\tau\) has trace one, so the second term contributes precisely \(R_i\) on leg \(i\) in the formula
\[
 \rho=a\lvert A\rangle\langle A\rvert
   +\tau\,\frac{I_{16}}{16}\otimes\bigotimes_{i=1}^4\frac{R_i}{\tau}.
\]
This density matrix is positive with trace one. Conjugate each leg by \(\operatorname{diag}(s_j^{-1/2})\). Join facing legs with the positive operator \(\lvert\Phi\rangle\langle\Phi\rvert\), where \(\Phi=\sum_j\lvert jj\rangle\). Close exposed legs with \(\operatorname{diag}(s)\) and trace out the auxiliaries. Normalize the tile before taking products of copies. A mixed trial state suffices by the variational principle.

\subhead{Marking one interaction}
In a contraction with a ket and a bra, let \(e=\operatorname{vec}(\operatorname{diag}s)\). Each link splits into \(ee^{\mathsf T}\), which closes both ends separately, and \(I-ee^{\mathsf T}\), which keeps the link active. At \(g_0=3389/5000\) mark the energy by inserting its centered terms to first order in a formal variable \(\varepsilon\) with \(\varepsilon^2=0\).

For a link set \(P\) and \(F\subseteq P\), let \(\mathcal Z(F;\varepsilon)\) join the links in \(F\) and close the remaining ends. Center each energy by subtracting its reference value. For a cell, close all legs. For a bond group, join only that link between two cells and close all other legs. For each missing side add the \linked{\Upper/allow/first-g20/local.log}{field} given by the \linked{\Files/upper/test6785/repair/p3-review/REVIEW.md}{one-leg equation}. This field equals the first-order response of a leaf and its incident link at the neighboring cell. At order zero the marginal already gives the closed end. Thus subsets differing only by a leaf link cancel in
\[
 w_P+\varepsilon d_P=\sum_{F\subseteq P}(-1)^{|P|-|F|}\mathcal Z(F;\varepsilon).
\]
Only connected components of minimum degree at least two survive. The ordinary weight \(w_P\) controls normalization. The marked coefficient \(d_P\) contributes to the energy.
\end{paperpage}

\begin{paperpage}{UPPER BOUND\quad / \quad NORMALIZATION}{From connected graphs to an energy}
\chaptertitle{From connected graphs to an energy}
A component \(P\) is a nonempty connected set of active links. Write \(V(P)\) for its cells and \(n_P=|V(P)|\). Two neighboring cells can have an inactive link between them. Summing over link sets retains all such choices. On a finite domain \(\Lambda\), let \(Z_\Lambda\) sum the products of \(w_P\) over vertex-disjoint families, with 1 for the empty family. Once one component is marked, the others must avoid its cells. Its normalized contribution is \(d_P Z_{\Lambda\setminus V(P)}/Z_\Lambda\).

\subhead{Why division is safe}
Put \(B=500/499\), \(p_+=3/250\), \(p_-=1/500\). The \linked{\Upper/g20/best6.log}{ordinary sums} over translation classes satisfy
\[
 \sum_{[P]} n_P B^{n_P-1}\max(\pm w_P,0)\le p_\pm .
\]
Split the families according to which component, if any, contains \(x\). This gives
\[
 \frac{Z_\Lambda}{Z_{\Lambda\setminus\{x\}}}
  =1+\sum_{\substack{P\ni x\\V(P)\subseteq\Lambda}}
      w_P\,\frac{Z_{\Lambda\setminus V(P)}}{Z_{\Lambda\setminus\{x\}}}.
\]
Start with \(Z_\varnothing=1\). Delete the other \(n_P-1\) cells one at a time in smaller domains. Each inverse ratio is at most \(B=(1-p_-)^{-1}\) by induction. At most \(n_P\) translates contain \(x\). The two sums put the displayed ratio in \([1-p_-,1+p_+]\), closing the induction and proving positivity. Hence a marked component costs at most \(B^{n_P}|d_P|\) in absolute value.

\subhead{The energy identity}
For a tile \(T\) of side \(L=10^{12}\), let \(h\) be the scalar internal reference per cell and \(b_x,b_y\) the reference values of its two outgoing bond groups. Let \(E_{\rm in}\) be the total energy of bonds inside the normalized tile and \(F_{\rm ext}\) the normalized contribution of the artificial exterior fields. Comparing first-order coefficients before and after expanding in components gives
\[
 E_{\rm in}-L^2h-L(L-1)(b_x+b_y)+F_{\rm ext}
  =\sum_{P:\,V(P)\subseteq T} d_P\frac{Z_{T\setminus V(P)}}{Z_T}.
\]
The sum includes placements. We must remove the artificial fields and add the real bonds between tiles. Their contribution per cell remains of order \(1/L\) even in the infinite lattice, because the tile size is fixed.

\subhead{What the finite calculation covers}
The \linked{\Upper/review/CONSTRUCTION.md}{cycle rank} is \(|P|-n_P+1\). Rank one gives polygons, treated through perimeter 18 with a return bound from 20 onward. Rank two gives two loops sharing a vertex, two loops joined by a path, or three paths between two vertices. At higher ranks the \linked{\Upper/review2/HIGHER.md}{finite calculation} covers 8 to 17 cells. From 18 cells onward the \linked{\Upper/review3/README.md}{remaining estimates} use strips for shorter sides up to 15, then row transfers for widths 16 to 22 and geometric bounds for widths from 23. Both orientations enter. For a valid ordering of blocks, a contraction is a sequence of maps from incoming to outgoing indices. Their operator norms multiply to bound its magnitude.
\end{paperpage}

\begin{paperpage}{UPPER BOUND\quad / \quad ENERGY COMPARISON}{The energy crossing}
\chaptertitle{How small a margin is enough?}
We reserve \((C+1)/L\) per cell for boundary terms and missing placements, with \(C\approx47.41246\). Keeping the positive weight of available unit squares sharpens the \linked{\Upper/review2/INTERIOR.md}{interior estimate}. The table includes both the first reserve and a further \(1/L\) for this refinement.

\subhead{Energy advantage at g = 0.6778}
\par\noindent\begingroup
\labsize{10.45}\renewcommand{\arraystretch}{1.19}
\begin{tabular*}{\dimexpr\linewidth-3bp\relax}{@{\hspace{2bp}}l@{\extracolsep{\fill}}r@{\hspace{3bp}}}
\textbf{Contribution} & \textbf{Millionths per four-spin cell}\\
\noalign{\color{Rule}\hrule height .55bp}
Interior estimate after both reserves & 127.62247823\\
Four improvements for rank two & 87.33681039\\
Larger graphs with shorter side up to 15 & 81.22256121\\
Widths 16 through 22 and widths from 23 & 34.29874780\\
Finite graphs and signed corrections & 14.10291744\\
Further improvement from degree-two chains & 44.93596416\\
\noalign{\color{Rule}\hrule height .55bp}
\color{Rust}\bfseries Total \(M\) & \color{Rust}\bfseries 389.51947923\\
\end{tabular*}%
\par\endgroup
We round the \linked{\Upper/review3/paths.json}{eleven gains} down before grouping. Each compares two estimates of the same terms. Replacing \(q\) by \(q'\) under a common cap \(c_0\) saves only \(\min(q,c_0)-\min(q',c_0)\).

\subhead{Changing the coupling without changing the state}
For this fixed state the energy per spin \(E(g)\) is affine. Setting only the edge coefficient to zero in the \linked{\Upper/slope/DIMER.md}{energy insertion} gives \(E(0)\le 7/625\). Converting \(M\) from cells to spins gives, for \(0\le g\le g_0\),
\[
 E(g)\le \frac{g}{g_0}\left(-\frac38-\frac{M}{4\cdot10^6}\right)
          +\left(1-\frac{g}{g_0}\right)\frac7{625}.
\]
\vskip 4bp
\diagram{\EnergyFigure}
\figuretext{3}{The line bounds the trial energy from above. At the filled point it lies below the dimer energy. The open point gives an inconclusive estimate at the next smaller millionth.}
At \textbf{0.677630} the margin exceeds \textbf{0.49206429 millionths per spin}. The ground energy is no higher. It is concave as the infimum of affine functions. Starting at \(-3/8\), it cannot return to that value after falling below it. Thus \(\gd\le0.677630\).
\end{paperpage}

\begin{paperpage}{EVIDENCE\quad / \quad NUMERICAL LIMITS}{What the calculations assume}
\chaptertitle{What the calculations assume}
The exact final fractions depend on large matrix calculations. Both bounds assume correct evaluation of the specified operators, valid integer ranges and conversions, and the stated floating-point error models for all operations. The linked derivations, inputs and records form part of the argument.

\subhead{Residuals and rounding in the lower bound}
The \linked{\Lower/PROOF.md}{lower calculation} uses binary64 rounding to nearest. For an ordinary dot product of length \(m\), it assumes absolute error at most \(\gamma_{2m+2}\sum_j|x_jy_j|\), where \(\gamma_k=k/(2^{53}-k)\). It checks residuals of proposed factors and includes the costs of the stated cutoffs and grids. The argument assumes stable binary32 storage of matrix panels and exact promotion to binary64. The program measures the rounding loss from the cast.

Let \(U\) be a signed orbit basis for one of the eight blocks on page~3. Set \(A_1=dU^*K_1U\), \(X=2U^*N_iU\) and \(k=349441\). The \linked{\Lower/LOCAL.md}{second test} uses the integer center \(A_1-kX+\floor{A_1/8963}\). After division by \(d\) the entrywise error is at most \(1/d\), hence the norm error is at most \(n/d\) for a block of order \(n\). Flooring entries gives no matrix ordering. Divide the verified residual by the largest orbit size in each block, using \(N_i\preceq9I\). Rounding down to trillionths and taking the minimum gives \(1730/10^{12}\). Adding \(18k/d\) gives \(\alpha\).

For each block \(X_c=Q_0^*M_{01}Q_1\) on page~4, the tests \(\opnorm{Y-X_c}\le\eta\) and \((1-\eta)^2I-Y^*Y\succeq\rho I\) give \(\opnorm{X_c}\le\eta+\sqrt{(1-\eta)^2-\rho}\). The largest upper estimate determines \(r\).

\subhead{Matrix warnings in the upper bound}
The \linked{\Upper/review2/NUMERICS.md}{upper calculation} also assumes the specified bounds on sums, matrix products, norms, scaling, elementary functions and underflow, including finiteness wherever required. Apply the \linked{\Upper/review3/NUMERICS.md}{corrections} to the earlier estimates. The first ordinary run logged 245 warnings of each kind in matrix products, for division by zero, overflow and invalid values. Some large jobs suppressed warnings.

The \linked{\Upper/review2/flags-old.log}{control products} gave exact answers even when warnings appeared. A second evaluation on the same Apple Accelerate backend changed 30 of 218 ordinary bounds, 13 upward, by at most \(2^{-53}\) in absolute value. The energy estimate uses the first table. Whether the warnings affected any retained values remains unknown.

\subhead{What can be reproduced}
From the \linked{\Code}{release directory}, run \code{python3 -IBu check.py} with Python 3.12. It checks file hashes, deductions from the saved records, the submitted outputs and the interval comparisons. It does not recompute the large matrices.

The \linked{\Code/lower}{full lower replay} uses a separate 388 MB witness. The primary run reached 7.86 GB of resident memory. The \linked{\Files/upper/REPLAY.md}{upper replay} regenerates 90 stages from archived prerequisites. It compares 136 products and 12 selections of log data. One original stage took about 58 minutes. The archive specifies which records require byte equality.
\end{paperpage}

\begin{paperpage}{SOURCES\quad / \quad CONTRIBUTIONS}{Provenance, credit and scope}
\chaptertitle{What the numbers establish}
Finite clusters gave bounds of \(0.5914\) and \(0.7050\)~[6]. Corboz and Mila~[5] reported a variational upper bound of \(0.6768\) at bond dimension 10 with an approximate tensor contraction. That number is below our upper endpoint. Their estimate \(0.675(2)\) means \(0.675\) with an uncertainty of \(0.002\). Both this value and the \(0.6754(2)\) obtained from 44 and 48 spins~[7] lie inside our interval. Our bounds establish neither the next phase nor the order of the transition.

\subhead{The two submitted programs}
The \linked{\LTS}{Left to Solve problem} took its lower threshold from a \href{https://openrsi.foundation/openrsi-physics/discoveries/D20/}{machine-checked result at \(0.63\)} without expert sign-off. Its upper threshold was \(0.7050\). Each job had one CPU, 2 GiB and 600 seconds.
\par\noindent\begingroup\labsize{10.5}\renewcommand{\arraystretch}{1.42}
\begin{tabular*}{\dimexpr\linewidth-3bp\relax}{@{\hspace{2bp}}l@{\extracolsep{\fill}}rr@{\hspace{3bp}}}
\textbf{Calculation} & \textbf{Lower endpoint} & \textbf{Upper endpoint}\\
\noalign{\color{Rule}\hrule height .55bp}
Compact \PR{405940}{lower} and \PR{402548}{upper} submissions & 0.65506 & 0.6785\\
\noalign{\color{Rule}\hrule height .45bp}
\color{Rust}\bfseries Full research calculations & \color{Rust}\bfseries 0.657072465 & \color{Rust}\bfseries 0.677630\\
\noalign{\color{Rule}\hrule height .55bp}
\end{tabular*}%
\par\endgroup
The compact programs passed the \linked{\Code/lts}{hosted computations} in 259 and 326 seconds, respectively, and awaited review on December 29. Neither hosted job verified the full research interval.

\subhead{Building on earlier contributions}
Our lower construction uses \PR{228728}{Lauri Lehtinen's nine-dimer patch} and \PR{258009}{enjoymoon-busdriver's paired geometry and spin tree}. Related steps include \PR{324850}{magnusbjorklof's symmetry and compression work} and \PR{262576}{our earlier pair calculation}. The strip proposals by \PR{278318}{mrcoven94} and \PR{287699}{Ajaypal260} preceded \PR{292544}{our strip calculation}. For the present upper bound we replaced the strips with square tiles.

The \linked{\Code/comparison}{December 29 snapshot} at 19:58 UTC lists 31 open proposals. Excluding our own gives the two comparison endpoints in Figure~1, from \PR{324850}{magnusbjorklof} and \PR{383949}{green87945}. The percentages compare widths of intervals. They do not establish priority.

\subhead{References}
\begingroup\plain{10.9}{14.25}\setlength{\parskip}{3bp}
\citationline{1}{B. S. Shastry and B. Sutherland, \href{https://doi.org/10.1016/0378-4363(81)90838-X}{\textit{Physica B+C} \textbf{108}, 1069 (1981)}. Exact dimer ground state.}
\citationline{2}{H. Kageyama et al., \href{https://doi.org/10.1103/PhysRevLett.82.3168}{\textit{Phys. Rev. Lett.} \textbf{82}, 3168 (1999)}. The copper dimer network in \(\mathrm{SrCu_2(BO_3)_2}\).}
\citationline{3}{S. Miyahara and K. Ueda, \href{https://doi.org/10.1103/PhysRevLett.82.3701}{\textit{Phys. Rev. Lett.} \textbf{82}, 3701 (1999)}. The model for the crystal.}
\citationline{4}{M. E. Zayed et al., \href{https://doi.org/10.1038/nphys4190}{\textit{Nature Phys.} \textbf{13}, 962 (2017)}. Neutron scattering under pressure.}
\citationline{5}{P. Corboz and F. Mila, \href{https://doi.org/10.1103/PhysRevB.87.115144}{\textit{Phys. Rev. B} \textbf{87}, 115144 (2013)}. Tensor networks at zero field.}
\citationline{6}{U. L\"ow and E. M\"uller-Hartmann, \href{https://doi.org/10.1023/A:1013871430856}{\textit{J. Low Temp. Phys.} \textbf{126}, 1135 (2002)}. Finite-cluster bounds.}
\citationline{7}{H. Nakano and T. Sakai, \href{https://doi.org/10.7566/JPSCP.38.011166}{\textit{JPS Conf. Proc.} \textbf{38}, 011166 (2023)}. Numerical diagonalization.}
\endgroup
\pagenote{\textbf{AI use.} AJ Ghergich directed the research. OpenAI GPT-6.3 Astra in Codex developed much of the mathematics and code, ran the calculations, performed separate checks and helped write this paper. Independent human verification remains open.}
\end{paperpage}

\end{document}